\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\Zs}{\mathcal Z}

\newcommand{\R}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}

\newcommand{\id}{\mathrm{id}}
\newcommand{\la}{\lambda}

\DeclareMathOperator{\tr}{tr}

\newcommand{\Prb}{\mathbb P}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ii}{\mathrm i}
\newcommand{\K}{\mathcal K}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Ac}{A_n(w)}
\newcommand{\Cc}{A_n(1)}
\newcommand{\rat}{\mathcal R}
\newcommand{\aratio}{\mathfrak a}
\newcommand{\ZZ}{\mathbb Z}
\hypersetup{pdftitle={Relative eigenvalue asymptotics for weighted Laplace Gram matrices},pdfauthor={Sultan Zhanakhmetov}}
\title{\vspace{-1.5em}Relative eigenvalue asymptotics for\\weighted Laplace Gram matrices}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\date{}
\begin{document}
\maketitle\vspace{-1.5em}
\begin{abstract}
We compare the Gram matrices of $d_i e^{-x_i r}$ in $L^2(w(r)\dd r+\mathrm d\nu)$ and in $L^2(\mathrm dr)$ on the positive half-line. Here $\nu$ is any fixed finite positive Borel measure, possibly zero. Suppose that $w$ is locally integrable up to zero, has a positive essential lower bound on each $[\delta,\infty)$ with $\delta>0$, and tends to $c>0$ at infinity. The ratio of the $k$th largest eigenvalues tends to $c$ as $k\to\infty$, uniformly over all dimensions $n\ge k$, distinct complex exponents in a fixed compact subset of the open right half-plane and nonzero complex amplitudes. This includes the smallest eigenvalue. We first compare squared approximation errors for systems of M\"untz powers. Stochastic ordering of principal minors transfers the comparison to elementary symmetric functions. A two-circle argument then recovers the individual eigenvalues using a geometric gap in just one spectrum. For $\nu=0$ and weights bounded above and away from zero with $w(r)-c=O((1+r)^{-p})$, $p>1/2$, we prove the sharp uniform order $O(k^{-1/2})$. For slowly varying weights the comparison factor is $w(k)$. A separate application to regular grids reaching zero includes the Hilbert matrix in the central spectral range.
\end{abstract}

\section{Introduction and results}
A collection of nearly coincident exponentials can have a Gram matrix with arbitrarily small least eigenvalue even in fixed dimension. We ask how much that eigenvalue, or any eigenvalue of large index, changes when the underlying measure is reweighted. No minimum spacing is imposed.

Fix a compact $\K\subset\{z:\re z>0\}$ and bounds $0<a\le\re x\le|x|\le b$ on $\K$. Number the nodes from $0$ to $n-1$ and the eigenvalues from $1$ in decreasing order, counting multiplicities. Take distinct $x_i\in\K$ and $d_i\in\mathbb C\setminus\{0\}$. Define
\begin{equation}\label{matrix}
 F_w(s)=\int_0^\infty e^{-sr}w(r)\dd r,\qquad
 \Ac=\big[d_i\overline{d_j} F_w(x_i+\overline{x_j})\big],
 \quad \Cc=\left[\frac{d_i\overline{d_j}}{x_i+\overline{x_j}}\right].
\end{equation}
Our basic assumption on the fixed measurable weight is
\begin{equation*}\tag{W}\label{W}
 w\ge0,\quad w\in L^1_{\rm loc}([0,\infty)),\quad
 \underset{r\ge\delta}{\operatorname{ess\,inf}}\,w(r)>0\quad(\delta>0),
 \qquad \lim_{r\to\infty}w(r)=c\in(0,\infty).
\end{equation*}
An essential limit suffices. Let $\nu$ be any fixed finite nonnegative Borel measure on $[0,\infty)$, including the zero measure. Write $A_n(w,\nu)$ for \eqref{matrix} with $F_w(s)$ replaced by $F_w(s)+\int_{[0,\infty)}e^{-sr}\dd\nu(r)$. Thus $A_n(w,0)=\Ac$. An atom of mass $h$ at $r_0$ adds $h zz^*$ with $z_i=d_i e^{-x_i r_0}$.

\begin{theorem}[Relative eigenvalue asymptotics]\label{main}
Under \eqref{W},
\begin{equation}\label{goal}
 \lim_{K\to\infty}
 \sup_{\substack{n\ge k\ge K\\ x_i\in\K\ \mathrm{distinct}\\d_i\ne0}}
 \left|\frac{\la_k(A_n(w,\nu))}{c\,\la_k(\Cc)}-1\right|=0 .
\end{equation}
In particular \eqref{goal} holds along $k=n$. Only $\K,w,\nu$ are fixed.
\end{theorem}

\begin{theorem}[Slow variation]\label{slow}
Keep the compact set, measure $\nu$ and amplitude assumptions of Theorem~\ref{main}. Suppose $w\ge0$ is measurable, locally integrable up to zero and essentially bounded below by a positive constant on each compact subinterval of $(0,\infty)$. Assume $w$ is eventually finite, strictly positive and slowly varying, that is, $w(tr)/w(r)\to1$ as $r\to\infty$ for every $t>0$. Then uniformly as in \eqref{goal},
\[
 \frac{\la_k(A_n(w,\nu))}{w(k)\la_k(\Cc)}\to1 .
\]
For example $w(r)=\log(e+r)$ gives the factor $\log k$ to relative accuracy $1+o(1)$.
\end{theorem}

Theorem~\ref{slow} contains Theorem~\ref{main}. We state the
constant case separately because its proof is shorter and leads
to the rate in Theorem~\ref{rate}.

All integrals in \eqref{matrix} exist for $\re s>0$ (use the Potter bound in Section~7 for Theorem~\ref{slow}). Both matrices are positive definite. Indeed, a zero quadratic form would force a linear combination of the exponentials to vanish almost everywhere on a half-line, hence everywhere there by continuity. Differentiating at any interior point up to order $n-1$ gives an invertible Vandermonde system after nonzero column scalings. We take inner products linear in the first entry and allow complex coefficients throughout.

The proof of Theorem~\ref{main} ends in Section~5 and does not use Theorem~\ref{slow}. We prove a sharp rate in Theorem~\ref{rate}, treat slowly varying weights in Theorem~\ref{slow} and give an application to the Hilbert grid in Theorem~\ref{grid}. Only the grid application uses an earlier eigenvalue asymptotic.

For instance $w(r)=1-e^{-r}$ gives $F_w(s)=1/(s(s+1))$. Also $w(r)=1+r^{-p}$ with $0<p<1$ gives $F_w(s)=1/s+\Gamma(1-p)s^{p-1}$. In both cases the ratio tends to one, although the first weight vanishes at zero and the second is unbounded there.

\paragraph{Notation in the series.}
In the grid notation of \cite{Z20,Z21,Z22}, $d_i=\chi(t_i)\sqrt{w_i}$ absorbs the quadrature weight $w_i$ and the diagonal factor. The function $w$ here replaces $\theta(r/n)$ of \cite{Z22} by a fixed weight $w(r)$. We retain $\la_k$, $\Zs_{n,k}$ and $\aratio_{n,k}$ for eigenvalues, sums of principal minors and their consecutive ratios. On real intervals $a,b$ may be taken as in \cite{Z22}. No grid or equilibrium hypothesis enters \eqref{goal}.
In \cite{Z21,Z22} the letter $\varrho$ denotes the limiting ratio
$e^{-S_\ph'(q)}$ of consecutive eigenvalues. Here it is only a
uniform upper bound for such ratios. Condition \eqref{W} concerns
$w$ and differs from the condition (W) on $\chi$ in \cite{Z20}.

\subsection*{Two comparison results}
Put $W(u)=w(-\log u)$ for $0<u<1$. For a finite set $\Lambda$ in $\K-1/2=\{x-1/2:x\in\K\}$ and a further exponent $\alpha$ in that set outside $\Lambda$, define $u^\gamma=\exp(\gamma\log u)$ for $0<u<1$ and put
\[
 \Delta_W(\alpha;\Lambda)=
 \inf_{h\in\operatorname{span}\{u^\gamma:\gamma\in\Lambda\}}
 \int_0^1|u^\alpha-h(u)|^2W(u)\dd u .
\]
Thus $\Delta_W$ is a squared error. Write $\Delta_1$ for the case $W=1$.

\begin{theorem}[Comparison of M\"untz approximation errors]\label{muntz}
Under \eqref{W},
\[
 \lim_{m\to\infty}
 \sup_{\substack{|\Lambda|=m\\ \alpha\notin\Lambda}}
 \left|\frac{\Delta_W(\alpha;\Lambda)}{\Delta_1(\alpha;\Lambda)}-c\right|=0,
\]
where the supremum has the exponent restrictions above.
\end{theorem}

For a positive list $\lambda=(\la_1,\ldots,\la_n)$ put
\[
 \Zs_{n,j}(\lambda)=[z^j]\prod_{i=1}^n(1+z\la_i),\qquad
 \aratio_{n,j}(\lambda)=\frac{\Zs_{n,j}(\lambda)}{\Zs_{n,j-1}(\lambda)}
 \quad(1\le j\le n).
\]
For a positive definite matrix we use the same notation with its eigenvalue list.

\begin{proposition}[Spectral comparison from consecutive coefficients]\label{reverse}
Consider any family of pairs of decreasing positive lists $\lambda,\mu$ of the same length $n$, allowing ties and varying $n$. Suppose that for a common $0<\varrho<1$,
\[
 \la_{j+1}\le\varrho\la_j\quad(1\le j<n),\qquad
 \frac{\aratio_{n,j}(\mu)}{\aratio_{n,j}(\lambda)}\longrightarrow c>0
 \quad(j\to\infty)
\]
uniformly over the family with $n\ge j$. Then $\mu_k/\la_k\to c$ uniformly over the family with $n\ge k\to\infty$.
\end{proposition}

There is no spacing assumption on $\mu$. Even for $\lambda$ the ratios need not have a limit. In \cite[Proposition 9.1]{Z20} one compares a single spectrum with its coefficient ratios under local geometric limiting hypotheses away from the last index. Here we compare two spectra and retain the last index. Sections~\ref{sec:errors} and~\ref{sec:reverse} prove the two comparison results independently. Section~\ref{sec:transfer} combines them.

\section{Relation to earlier work}
\paragraph{Relative perturbations.}
A global relative form bound alone need not approach the target in \eqref{goal}. For $w(r)=1+e^{-r}$ the relative change on the $i$th coordinate vector is $2\re x_i/(2\re x_i+1)\ge 2a/(2a+1)$. For background on relative matrix perturbations see \cite{Ip}. The compact change of metric in \cite[Lemma 5.1(i)]{NS} assumes an eigenvalue equivalent $\psi(j)$ with $t\mapsto\log\psi(e^t)$ uniformly continuous. This forces consecutive ratios to tend to one, whereas our reference matrices have the uniform gap proved in Section~\ref{sec:transfer}. Also, on the full half-line a bounded multiplier $w-c$ that is nonzero on a set of positive measure is not compact. One can take normalized indicators of disjoint sets of finite positive measure on which its modulus is bounded below.

\paragraph{Cauchy matrices.}
For $X=\operatorname{diag}(x_i)$ and $d=(d_i)_i$ the identity $X\Cc+\Cc X^*=dd^*$ relates the reference matrix to the controllability Gramians studied in \cite{ASZ}. Indeed $\Cc=\int_0^\infty e^{-rX}dd^*e^{-rX^*}\dd r$ for the diagonal system with generator $-X$ and input vector $d$. Nonreal exponents represent damped oscillations. The gap estimate below is a degree-one instance of the displacement approach of Beckermann and Townsend \cite[Theorem 2.1]{BT}. Pushnitski and Treil \cite{PT} study an inverse spectral map for weighted Cauchy matrices. The present question concerns a comparison between two kernels at the same index.

\paragraph{Orthogonalization and determinants.}
For the classical M\"untz--Legendre system see Borwein, Erd\'elyi and Zhang \cite{BEZ} and for interior asymptotics see Stef\'ansson \cite{St}. Our proof uses the classical rational product for orthogonalized exponentials and allows the whole list to vary with its length. The Blaschke factors also occur in the model-space determinant theorem of B\"ottcher \cite[Theorem 1.2]{Bo}. Here multiplication by $w$ acts in the original time variable. A Toeplitz symbol acting by boundary multiplication after the Laplace transform would give a different compression in general.

A related special case occurs when real nodes coalesce at a fixed $x_0>0$. At each fixed size, Newton divided differences in the exponent give a triangular change of basis independent of the weight. Its determinant cancels in a ratio of Gram determinants. The divided differences of order $j$ converge to $(-r)^je^{-x_0r}/j!$ and are bounded by $r^je^{-ar}/j!$ by the mean value formula. Dominated convergence applies to each entry under \eqref{W}. After $y=2x_0r$, the limiting determinant ratio is therefore
\[
 c^m\frac{H_m(e^{-y}U(y))}{H_m(e^{-y})},\qquad
 H_m(h)=\det\left[\int_0^\infty y^{i+j}h(y)\dd y\right]_{i,j=0}^{m-1},
 \quad U(y)=w(y/(2x_0))/c .
\]
For positive smooth $U$ with $U-1$ of Schwartz class, formula (1) of Basor, Chen and Widom \cite{BCW} at Laguerre parameter zero gives a logarithm of the form $m\log c+C_1\sqrt m+C_2+o(1)$. Consecutive ratios thus tend to $c$ in this iterated limit. Their expansion gives finer determinant information in this setting. Theorem~\ref{muntz} permits arbitrary distinct nodes at each size, including simultaneous coalescence as $m$ grows. A divided-difference change of basis does not in general preserve individual eigenvalues.

The relative formula in \cite{Z22} treats a varying argument $r/n$ on analytic grids at fixed interior mass. Substitution of $\theta_n(u)=w(nu)$ would require estimates uniform in that varying symbol. The proof of Theorem~\ref{main} is independent of the spectral asymptotics in \cite{Z20,Z21,Z22}. We are not aware of an earlier individual relative asymptotic with the simultaneous uniformity in \eqref{goal}.

\section{Uniform comparison of squared errors}\label{sec:errors}
\subsection{The unweighted residual}
Write $f_x(r)=e^{-xr}$ and work first in $L^2(0,\infty;\dd r)$. Given $m+1$ distinct nodes, relabel them locally as $y_1,\ldots,y_{m+1}$ in any order with the target last. Set $E_p=\operatorname{span}\{f_{y_1},\ldots,f_{y_p}\}$, $E_0=\{0\}$, and
\[
 D_w(m)=\inf_{h\in E_m}\int_0^\infty w(r)|f_{y_{m+1}}(r)-h(r)|^2\dd r,
 \qquad Q_m(w)=D_w(m)/D_1(m).
\]
The substitution $u=e^{-r}$ gives $D_w(m)=\Delta_W(y_{m+1}-1/2;\{y_j-1/2:j\le m\})$, since $\dd r=-\dd u/u$. All estimates below are independent of the particular ordered list.

For the Laplace transform $\widehat v(z)=\int_0^\infty e^{-zr}v(r)\dd r$ let
\[
 B_y(z)=\frac{z-\overline y}{z+y},\qquad
 B^{[p]}(z)=\prod_{\ell=1}^p B_{y_\ell}(z),\qquad B^{[0]}=1 .
\]
Define $v_p$ by
\begin{equation}\label{blaschke}
 \widehat v_p(z)=\frac{\sqrt{2\re y_p}}{z+y_p}B^{[p-1]}(z).
\end{equation}
Partial fractions at the distinct poles show that $v_p\in E_p$. Evaluation at the earlier $\overline{y_\ell}$, where $\widehat v_p(\overline{y_\ell})=\langle v_p,f_{y_\ell}\rangle$, gives orthogonality to $E_{p-1}$. Plancherel on the imaginary axis gives
\[
 \|v_p\|_2^2=\frac1{2\pi}\int_{\R}\frac{2\re y_p}{|\ii t+y_p|^2}\dd t=1,
\]
since $|B_y(\ii t)|=1$. Finally $v_p(0)=\lim_{z\to+\infty}z\widehat v_p(z)=\sqrt{2\re y_p}$, by the finite exponential expansion. Thus these are the orthonormal residuals with a fixed phase. No bound on the partial fraction coefficients is required.

Let $v=v_{m+1}$. The unweighted residual of $f_{y_{m+1}}$ is a scalar multiple of $v$ with squared modulus $D_1(m)$. Translating by the unweighted projection and rescaling gives
\begin{equation}\label{variational}
 Q_m(w)=\inf_{h\in E_m}\int_0^\infty w|v+h|^2\dd r .
\end{equation}

\begin{lemma}[Local mass]\label{mass}
Uniformly for $1\le T\le m$,
\begin{equation}\label{local}
 \int_0^T |v_{m+1}|^2\dd r\le C_{a,b}\sqrt{T/m}.
\end{equation}
\end{lemma}
\begin{proof}
For $0<\sigma\le1$, Plancherel on $\re z=\sigma$ gives
\begin{equation}\label{planch}
 \int_0^\infty e^{-2\sigma r}|v|^2\dd r
 =\frac1{2\pi}\int_{\R}
 \frac{2\re y_{m+1}}{|\sigma+\ii t+y_{m+1}|^2}
 \prod_{j=1}^m\left(1-\frac{4\sigma\re y_j}{|\sigma+\ii t+y_j|^2}\right)\dd t .
\end{equation}
The product factors lie in $[0,1]$. We have
$|\sigma+\ii t+y|^2\asymp_{a,b}1+t^2$ by the real part bound on bounded intervals and the triangle inequality for $|t|\ge2(1+b)$. The integrand is bounded by $C(1+t^2)^{-1}\exp(-\eta m\sigma/(1+t^2))$ for some $\eta>0$. Set $\sigma=1/T$. On $|t|\le1$ the integral is $O(e^{-\eta m\sigma/2})$. On $|t|>1$ it is bounded by $2C\int_1^\infty t^{-2}e^{-\eta m\sigma/(2t^2)}\dd t=O((m\sigma)^{-1/2})$ by $s=\sqrt{m\sigma}/t$. Multiply by $e^2$ to conclude.
\end{proof}

\subsection{Bounded weights and a lower bound}
First assume $0<\eta_0\le w\le M_0<\infty$ almost everywhere. Since $\langle v+h,v\rangle=1$ for $h\in E_m$, weighted Cauchy--Schwarz and $h=0$ in \eqref{variational} yield
\begin{equation}\label{sandwich}
 \left(\int_0^\infty |v|^2/w\dd r\right)^{-1}
 \le Q_m(w)\le\int_0^\infty w|v|^2\dd r .
\end{equation}
For any bounded function $p$ with essential limit $p_\infty$, the integral of $(p-p_\infty)|v|^2$ tends uniformly to zero. Indeed, the integral up to a fixed $T$ tends to zero by Lemma~\ref{mass}, and the tail is bounded by $\|p-p_\infty\|_{L^\infty(T,\infty)}$. Applying this to $w$ and $1/w$ gives $Q_m(w)\to c$ uniformly.

For general \eqref{W} fix $\delta>0$ and $M>c$. Set $w_0(r)=\mathbf1_{[\delta,\infty)}(r)\min(w(r),M)$ and $w_1(r)=\min(w(r+\delta),M)$. The infimum defining $D_w$ is monotone in $w$. Changing variables $r=s+\delta$ in $D_{w_0}$, factor $e^{-\delta y_{m+1}}$ out of the residual. Each coefficient of a preceding exponential is then multiplied by a nonzero constant, leaving the set of admissible coefficients unchanged. Consequently
\[
 Q_m(w)\ge Q_m(w_0)=e^{-2\delta\re y_{m+1}}Q_m(w_1).
\]
The bounded case applies to $w_1$ with constants allowed to depend on $\delta,M$. Thus the lower limit of the infimum over lists is at least $ce^{-2b\delta}$. Letting $\delta\downarrow0$ gives the required uniform lower bound.

\subsection{A trial function for locally integrable weights}
The upper bound in \eqref{sandwich} by itself does not control an unbounded multiplier using only local $L^2$ mass. We modify the residual near zero.

\begin{lemma}[Endpoint cancellation]\label{smooth}
Fix an integer $L\ge1$. For $m\ge 2L$ there is a $g\in v+E_m$ such that
\[
 g(0)=0,\qquad \|g\|_2^2\le 1+\frac b{aL},\qquad
 \sup_{0\le r\le T}|g(r)|^2=O_{a,b,L,T}(m^{-1/4})
\]
for every fixed $T>0$.
\end{lemma}
\begin{proof}
Use the last $L$ preceding residuals to set
\begin{equation}\label{trial}
 g=v_{m+1}-\frac1L\sum_{p=m-L+1}^{m}
       \sqrt{\frac{\re y_{m+1}}{\re y_p}}\,v_p .
\end{equation}
The values at zero cancel. Orthogonality gives
$\|g\|_2^2=1+L^{-2}\sum_{p=m-L+1}^m (\re y_{m+1})/(\re y_p)\le1+b/(aL)$.

Factor $\widehat g=B^{[m-L]}H_L$. Explicitly, with empty products equal to one,
\[
 \frac{H_L(z)}{\sqrt{2\re y_{m+1}}}
 =J_{m+1}(z)-\frac1L\sum_{p=m-L+1}^m J_p(z),\qquad
 J_p(z)=\frac{1}{z+y_p}\prod_{\ell=m-L+1}^{p-1}B_{y_\ell}(z).
\]
On $z=\ii t$ each $|J_p|\le 1/a$. For $|t|\ge 2(1+b)$, use $|\ii t+y|\ge |t|/2$. Telescoping the unit-modulus product with $|B_y(\ii t)-1|\le4b/|t|$ gives
\[
 |J_p(\ii t)-1/(\ii t)|\le (4Lb+2b)/t^2 .
\]
The terms $1/(\ii t)$ cancel in $H_L$. Hence $|H_L(\ii t)|\le C_{a,b,L}/(1+t^2)$. Integration by parts, using $g(0)=0$, gives $\widehat{g'}(\ii t)=\ii t\widehat g(\ii t)$. It follows that
\[
 \|g'\|_2^2\le \frac{C_{a,b,L}^2}{2\pi}
       \int_{\R}\frac{t^2}{(1+t^2)^2}\dd t .
\]
By Lemma~\ref{mass} and the triangle inequality in \eqref{trial}, $\|g\|_{L^2(0,T)}=O_{a,b,L,T}(m^{-1/4})$, since $p-1\ge m-L\ge m/2$ for all terms. Integrating the derivative of $|g|^2$ from zero gives $|g(r)|^2\le2\|g\|_{L^2(0,T)}\|g'\|_2$ for $r\le T$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{muntz}]
Fix $\eps>0$ and take $T$ with $w\le c+\eps$ almost everywhere on $[T,\infty)$. For fixed $L$, \eqref{variational} and Lemma~\ref{smooth} imply
\[
 Q_m(w)\le
 \sup_{[0,T]}|g|^2\int_0^T w(r)\dd r+
 (c+\eps)\left(1+\frac b{aL}\right).
\]
Local integrability makes the first term tend uniformly to zero as $m\to\infty$. Taking the upper limit over all lists, then $L\to\infty$ and finally $\eps\downarrow0$, proves the upper bound. Together with the lower bound and the change of variables above, this proves the theorem.
\end{proof}

\paragraph{Adding a finite measure.}
Write $D_{w,\nu}$ and $Q_m(w,\nu)$ for the same quantities with integration against $w(r)\dd r+\mathrm d\nu(r)$ and unchanged denominator $D_1(m)$. The variational identity \eqref{variational} still holds since it rescales the same affine space of continuous functions. Positivity gives $Q_m(w,\nu)\ge Q_m(w)$. In the upper bound the extra term for fixed $L$ satisfies
\[
 \int |g|^2\dd\nu\le \nu([0,T])\sup_{[0,T]}|g|^2+
  2\|g\|_2\|g'\|_2\,\nu((T,\infty)).
\]
Indeed $g(0)=0$. The norms are uniformly bounded for fixed $L$ by the proof of Lemma~\ref{smooth}. First let $m\to\infty$, then $T\to\infty$. Thus the extra term vanishes uniformly, even for measures with unbounded support, and $Q_m(w,\nu)\to c$.

\section{Recovering the individual eigenvalues}\label{sec:reverse}
\begin{proof}[Proof of Proposition~\ref{reverse}]
Dividing the $\mu_i$ by $c$ divides their consecutive coefficient ratios by $c$. We may therefore take $c=1$. Suppress $n$ and put
\[
 F(z)=\prod_{i=1}^n(1+\la_i z)=\sum_{j=0}^n p_j z^j,\qquad
 G(z)=\prod_{i=1}^n(1+\mu_i z)=\sum_{j=0}^n q_j z^j,
 \qquad h_j=q_j/p_j .
\]
Here $p_j,q_j$ are scalar coefficients local to this proof. We have $h_j/h_{j-1}\to1$ uniformly for $n\ge j\to\infty$.

\paragraph{Reference coefficients.}
Let $P_j=\prod_{i=1}^j\la_i$, $P_0=1$, and $C_\varrho=\prod_{s\ge1}(1-\varrho^s)^{-1}<\infty$, the latter by summability of $\varrho^s$. Then
\begin{equation}\label{prod}
 P_j\le p_j\le C_\varrho P_j,\qquad
 C_\varrho^{-1}\la_j\le p_j/p_{j-1}\le C_\varrho\la_j\quad(j\ge1).
\end{equation}
Indeed the first $j$ entries give the lower bound. For indices $i_1<\cdots<i_j$ the product divided by $P_j$ is at most $\varrho^{\sum_{\ell=1}^j(i_\ell-\ell)}$. Write $s_\ell=i_\ell-\ell$ and drop the upper bound on $s_j$. Summing over $0\le s_1\le\cdots\le s_j$ gives $\prod_{\ell=1}^j(1-\varrho^\ell)^{-1}$ by using the independent increments $s_\ell-s_{\ell-1}$ with $s_0=0$. Division gives the remaining bounds.

\paragraph{Two circles and both tails.}
Fix $0<\eps<\min(1-\varrho,\varrho^{-1}-1)$. For either $t=1-\eps$ or $t=1+\eps$ put $R=t/\la_k$. For all nonnegative $\ell$ with the indicated indices available, \eqref{prod} gives
\begin{align}
 \frac{p_{k+\ell}R^{k+\ell}}{p_kR^k}
 &\le C_\varrho t^\ell\varrho^{\ell(\ell+1)/2},\label{right}\\
 \frac{p_{k-\ell}R^{k-\ell}}{p_kR^k}
 &\le C_\varrho t^{-\ell}\varrho^{\ell(\ell-1)/2}.\label{left}
\end{align}
Indeed the extra factors on the right tail use $\la_{k+s}/\la_k\le\varrho^s$ for $1\le s\le\ell$, whereas the left tail uses $\la_k/\la_{k-s}\le\varrho^s$ for $0\le s<\ell$.

We claim uniformly that
\begin{equation}\label{near}
 \sup_{|z|=R}\frac{|G(z)-h_k F(z)|}{q_kR^k}\longrightarrow0 .
\end{equation}
Choose $J\ge1$ so that $1/2\le h_j/h_{j-1}\le2$ for $J\le j\le n$ throughout the family. Take $k>J$. For $j\ge J$, the normalized absolute difference of the $j$th terms is
\[
 \left|\frac{h_j}{h_k}-1\right|\frac{p_jR^j}{p_kR^k}
 \le C_\varrho(1+2^{|\ell|})\max(t,t^{-1})^{|\ell|}
             \varrho^{(|\ell|^2-|\ell|)/2},\qquad \ell=j-k .
\]
This is summable over $\ell\in\ZZ$. At each fixed offset the left side tends uniformly to zero by multiplying finitely many consecutive ratios or their reciprocals. Assign zero to missing offsets, including positive ones when $k=n$. Truncating the summable majorant and then taking the limit proves the claim for this part.

\paragraph{Uncontrolled initial coefficients.}
The terms of $F$ with $j<J$ are negligible by \eqref{left}. The initial $h_j$ may be unbounded across the family. Newton's inequalities for the positive list $\mu$ give $q_j/q_{j-1}\ge q_{j+1}/q_j$. Thus for $1\le j\le J$,
\[
 R\frac{q_j}{q_{j-1}}\ge R\frac{q_J}{q_{J-1}}
 \ge\frac{t}{2C_\varrho}\frac{\la_J}{\la_k}
 \ge \frac{t}{2C_\varrho}\varrho^{-(k-J)}=:L_k .
\]
For $L_k>1$ this yields
\[
 \sum_{j<J}\frac{q_jR^j}{q_kR^k}
 \le\frac1{L_k-1}\frac{q_JR^J}{q_kR^k}
 \le\frac{C_\varrho\,2^{k-J}t^{-(k-J)}
  \varrho^{(k-J)(k-J-1)/2}}{L_k-1}\longrightarrow0 .
\]
This completes \eqref{near}.

\paragraph{Lower bounds and labeling.}
For $|z|=R$ use $|1+\la_i z|\ge|1-R\la_i|$. Factor $R\la_i$ out of the first $k$ terms. Since $\varrho<t<\varrho^{-1}$,
\[
 \frac{|F(z)|}{p_k R^k}\ge
 \frac{|1-t^{-1}|}{C_\varrho}
 \prod_{\ell=1}^\infty(1-\varrho^\ell/t)
 \prod_{\ell=1}^\infty(1-t\varrho^\ell)>0 .
\]
For $i<k$ we used $(R\la_i)^{-1}\le\varrho^{k-i}/t$, and for $i>k$ we used $R\la_i\le t\varrho^{i-k}$. Extending either finite product to infinity decreases it, even when the starting product is empty. The bound is independent of the lists and $k$.

Since $q_k=h_kp_k$, \eqref{near} gives $|G-h_kF|<|h_kF|$ on both circles for all sufficiently large $k$. Rouch\'e's theorem gives identical zero counts for $G$ and $F$ inside each circle. The zeros $-1/\la_i$ have precisely $k-1$ representatives inside the smaller circle and $k$ inside the larger one by the gap. This includes $k=n$, when the larger circle contains all zeros. As all zeros of $G$ are $-1/\mu_i$, ordered by increasing modulus with multiplicity, the unique zero in the annulus is $-1/\mu_k$. Hence
\[
 (1+\eps)^{-1}<\mu_k/\la_k<(1-\eps)^{-1}.
\]
All thresholds for $k$ are uniform for fixed $\eps$. Let $\eps\downarrow0$ and restore the factor $c$.
\end{proof}

\section{From principal minors to the spectrum}\label{sec:transfer}
For a matrix $A$ write $A[I]$ for a principal submatrix on an index set $I$, and use determinant one for the empty submatrix. Set $C=\Cc$, $A=A_n(w,\nu)$ and
\[
 \rat(I)=\frac{\det A[I]}{\det C[I]} .
\]
By expanding $\det(\mathrm{Id}+zC)$ in its columns,
$\Zs_{n,j}(C)=\sum_{|I|=j}\det C[I]$, and likewise for $A$.

\subsection{Adding one point}
For any $i\notin I$ the Schur complement gives
\[
 \frac{\det A[I\cup\{i\}]}{\det A[I]}
 = \min_{v_i=1} v^* A[I\cup\{i\}]v
 =|d_i|^2\inf_{h\in\operatorname{span}\{f_{x_j}:j\in I\}}
        \int_{[0,\infty)}|f_{x_i}-h|^2(w\dd r+\mathrm d\nu) .
\]
The first equality follows by completing the square in the remaining entries of $v$, indexed by $I$. The integrand for the form against this measure is $|\sum_j\overline{v_j}d_j f_{x_j}|^2$. Since $d_j\ne0$, the coefficients at $j\in I$ range freely after division by $d_i$. In particular the Schur complement is monotone in the weight. Dividing by the formula for $C$ cancels $|d_i|^2$ and gives $\rat(I\cup\{i\})/\rat(I)=Q_{|I|}(w,\nu)$ for the corresponding list. Theorem~\ref{muntz} and its finite-measure extension therefore give numbers $\eps_m\downarrow0$ such that, for $m=|I|$ sufficiently large,
\begin{equation}\label{edge}
 (c-\eps_m)\rat(I)\le\rat(I\cup\{i\})\le(c+\eps_m)\rat(I)
\end{equation}
on every edge between the two levels. We may use the supremum of the absolute errors over all lengths at least $m$.

\subsection{Stochastic order of adjacent levels}
On subsets of $\{0,\ldots,n-1\}$ take the probability law
\[
 \Prb(I)=\frac{\det C[I]}{\det(\mathrm{Id}+C)}.
\]
Let $\Prb_j^C$ denote its conditional law given $|I|=j$, and $\EE_j^C$ the corresponding expectation. All levels have positive probability. For $Z=\operatorname{diag}(z_i)$ its multiaffine generating polynomial is
\[
 \frac{\det(\mathrm{Id}+CZ)}{\det(\mathrm{Id}+C)}
 =\frac{\det C}{\det(\mathrm{Id}+C)}\det(C^{-1}+Z).
\]
It has real coefficients and is nonzero if all $\operatorname{Im}z_i>0$, since $C^{-1}+Z$ has positive definite imaginary part. This is precisely the strongly Rayleigh property. By Borcea, Br\"and\'en and Liggett \cite[Theorem 4.19]{BBL}, for every increasing real function $f$ on the subset lattice,
\begin{equation}\label{order}
 \EE_m^C f\le\EE_{m+1}^C f\qquad(0\le m<n).
\end{equation}

For $m$ large enough that $\eps_m<c$, set $f(I)=\rat(I)$ at level $m$ and $f(I)=\rat(I)/(c-\eps_m)$ at level $m+1$. By \eqref{edge} this function is increasing on the two levels. Extend by zero below and by its maximum above. Applying \eqref{order} proves the lower bound in
\[
 (c-\eps_m)\EE_m^C\rat\le\EE_{m+1}^C\rat
 \le(c+\eps_m)\EE_m^C\rat .
\]
For the upper bound take $c+\eps_m$ in the denominator instead. This gives a decreasing function extended by its maximum below and zero above, to which \eqref{order} applies with the sign reversed. Since $\EE_j^C\rat=\Zs_{n,j}(A)/\Zs_{n,j}(C)$, we obtain
\begin{equation}\label{ratio}
 \left|\frac{\aratio_{n,m+1}(A)}{\aratio_{n,m+1}(C)}-c\right|\le\eps_m .
\end{equation}
No uniform bound on $\rat(I)$ itself was used.

\subsection{The reference gap}
\begin{proof}[Proof of Theorem~\ref{main}]
For completeness we give the rank-one argument underlying the degree-one bound of \cite{BT}. Let $s=\sqrt{ab}$, $D=\operatorname{diag}((x_i-s)/(x_i+s))$ and $u_i=\sqrt{2s}\,d_i/(x_i+s)$. Entrywise subtraction gives $C-DCD^*=uu^*$. Rank-one interlacing and the min--max principle yield
\[
 \la_{j+1}(C)\le\la_j(DCD^*)
 =\la_j(C^{1/2}D^*D C^{1/2})\le\|D\|^2\la_j(C)
 \quad(1\le j<n).
\]
The equality uses the common spectrum of $YY^*$ and $Y^*Y$ for $Y=DC^{1/2}$, including zero eigenvalues. By compactness and $\re x>0$,
\[
 \|D\|^2\le\max_{x\in\K}\left|\frac{x-s}{x+s}\right|^2<1 .
\]
Take any $\varrho\in(0,1)$ at least this large. For $\K=[a,b]$ the maximum is $((\sqrt b-\sqrt a)/(\sqrt b+\sqrt a))^2$ by endpoint evaluation.
Apply Proposition~\ref{reverse} with the spectra of $C$ and $A$ in that order, using \eqref{ratio}. The constants are independent of $n$, the nodes and the weights $d_i$. This proves \eqref{goal}.
\end{proof}

\section{A sharp uniform rate}
\begin{theorem}\label{rate}
In Theorem~\ref{main} take $\nu=0$ and assume, almost everywhere on $(0,\infty)$,
\[
 w(r)\ge\eta_0>0,\qquad |w(r)-c|\le C_0(1+r)^{-p},\quad p>1/2.
\]
Then $\la_k(\Ac)/(c\la_k(\Cc))=1+O(k^{-1/2})$ uniformly as in \eqref{goal}, with constants depending only on $\K,c,\eta_0,C_0,p$. The order cannot be improved uniformly, even at $k=n$ for real nodes in $[1,2]$ and $w(r)=1+e^{-r}$.
\end{theorem}
\begin{proof}
By \eqref{local}, the contribution of $[0,1]$ to $\int |w-c||v|^2\dd r$ is $O(m^{-1/2})$. On each $[2^j,2^{j+1}]$, $j\ge0$, the contribution is at most $C2^{-pj}\sqrt{2^{j+1}/m}$, using unit mass when $2^{j+1}>m$. Summation gives $O(m^{-1/2})$. The same order holds for $1/w$ since $|1/w-1/c|\le|w-c|/(c\eta_0)$. By \eqref{sandwich} and \eqref{ratio}, first $Q_m(w)$ and then the coefficient ratio in \eqref{ratio} equal $c+O(m^{-1/2})$.

\paragraph{Shrinking the circles.}
Normalize by $c$ as in Proposition~\ref{reverse}. In its notation $h_j/h_{j-1}=1+O(j^{-1/2})$. Restrict $t$ to a fixed closed neighborhood of $1$ inside $(\varrho,\varrho^{-1})$. For $|\ell|\le k/2$, summing the logarithmic increments and using $|e^u-1|\le|u|e^{|u|}$ yields
\[
 |h_{k+\ell}/h_k-1|\le C|\ell|k^{-1/2}\exp(C|\ell|/\sqrt k).
\]
Multiplication by \eqref{right} or \eqref{left} and summation costs $O(k^{-1/2})$ since even $\exp(C|\ell|)$ is absorbed by the Gaussian tail. The majorant for $j\ge J$, $|j-k|>k/2$, and the initial coefficient bounds in Section~\ref{sec:reverse} give $O(e^{-\eta k^2})$ for some $\eta>0$. Thus the left side of \eqref{near} is at most $C'k^{-1/2}$. The two infinite products in the lower bound for $F$ are bounded below by positive constants uniformly on this neighborhood, by comparison at its endpoints. Hence $|F|/(p_kR^k)\ge c_1|t-1|$ there. Use $t=1\pm D/\sqrt k$ with $D>C'/c_1$. The same zero counts yield the claimed rate.

\paragraph{Sharpness at the last index.}
Take $w=1+e^{-r}$ and real nodes in $[1,2]$. The integral on the left of \eqref{planch} with $\sigma=1/2$ is at least $c_2/\sqrt m$ for $m\ge1$. Indeed, on $4\sqrt m\le t\le8\sqrt m$ the first fraction is at least $c_3/m$ and the product is at least $(1-1/(4m))^m\ge3/4$. Since $1/(1+e^{-r})\le1-e^{-r}/2$, the lower bound in \eqref{sandwich} gives
\[
 Q_m(w)\ge 1+c_2/(2\sqrt m).
\]
For each fixed $m=n-1$ choose $n$ distinct real nodes, set the first $m$ amplitudes to one and the last to $\epsilon>0$. For each of the two positive Gram matrices let $H$ be its value at $\epsilon=1$, and $E_\epsilon=\operatorname{diag}(1,\ldots,1,\epsilon)$. Then
\[
 \frac{\epsilon^2}{\la_n(E_\epsilon H E_\epsilon)}
 =\|(\epsilon E_\epsilon^{-1}) H^{-1}(\epsilon E_\epsilon^{-1})\|
 \longrightarrow (H^{-1})_{n-1,n-1}
\]
in zero-based matrix indices. Its reciprocal is the last Schur complement. Therefore the ratio of least eigenvalues tends to $Q_m(w)$ as $\epsilon\downarrow0$. Choosing $\epsilon$ separately for each $m$ makes the ratio at least $1+c_2/(4\sqrt m)$. This proves worst-case sharpness.
\end{proof}

\section{Slow variation}
For a slowly varying weight tending to zero, the estimate $\int |g|^2\dd\nu=o(1)$ alone would not justify division by $w(m)$. We first obtain a power bound. For a related finite-order phase argument see Borichev, Fouchet and Zarouf \cite[Theorem 1]{BFZ} on Fourier coefficients of powers of a fixed finite Blaschke product.
Charpentier, Espoullier and Zarouf \cite[Theorem 2.4]{CEZ} prove
such bounds for powers uniformly over compact families of fixed
degree, also by compactness and van der Corput estimates.
Here the factors on the half-plane may all vary with $m$.

\begin{lemma}\label{global}
For fixed $L$ the function in \eqref{trial} satisfies $\sup_{r\ge0}|g(r)|=O_{\K,L}(m^{-\eta})$ for some $\eta>0$ depending only on $\K$.
\end{lemma}
\begin{proof}
Put $N=m-L$ and let $\tau_N$ be the empirical probability measure of the first $N$ nodes. Fourier inversion is absolute by the bound on $H_L$ in Lemma~\ref{smooth}. Up to a constant of modulus one the integrand for $2\pi g(r)$ is $H_L(\ii t)e^{\ii N\psi(t)}$, where logarithmic differentiation gives
\[
 \psi'(t)=r/N-P_{\tau_N}(t),\qquad
 P_{\tau}(t)=\int_{\K}\frac{2\re y}{(\re y)^2+(t+\operatorname{Im}y)^2}\dd\tau(y).
\]
Here $\tau$ ranges over probability measures on $\K$. The amplitude and its first derivative are uniformly bounded on bounded intervals by the rational formula for $J_p$. At infinity the amplitude is $O_L(|t|^{-2})$ and its derivative is $O_L(|t|^{-2})$ by differentiating the finite products.

We use the interval estimate for $j\ge2$ and $|\psi^{(j)}|\ge d>0$,
\[
 \left|\int_I H e^{\ii N\psi}\dd t\right|
 \le C_j(Nd)^{-1/j}\left(\sup_I|H|+\int_I |H'|\dd t\right).
\]
For completeness, it suffices by partial integration to bound the unweighted integral on all subintervals. Divide the phase by $d$ and put $B=Nd$. For derivative order one with monotone derivative of modulus at least one, integration by parts gives $O(B^{-1})$. At order $j$ the set where the normalized derivative of order $j-1$ has modulus below $B^{-1/j}$ is an interval of length at most $2B^{-1/j}$ by monotonicity and the derivative bound. On each remaining interval induction gives $O((B B^{-1/j})^{-1/(j-1)})$, as required.

Fix $T>4(1+b)$. For every probability measure on $\K$, $P_\tau$ is real analytic (the poles stay at distance at least $a$ from the real line), positive and tends to zero at infinity. If all positive-order derivatives vanished at one point, analyticity would force constancy on $\R$, contradicting positivity and decay. At each $t$ some derivative of order at least one is therefore nonzero. The derivatives depend continuously on the pair $(\tau,t)$ in the weak topology. Compactness of the probability measures on $\K$ times $[-T,T]$ gives a finite cover by product neighborhoods with interval second factors, each with one such derivative bounded away from zero. For fixed $\tau_N$ partition at the endpoints of the applicable intervals. On every piece a derivative of $\psi$ of order between two and a fixed $J$ is bounded away from zero, uniformly in $r$. The integral here is $O_L(N^{-1/J})$.

For $|t|\ge T$, differentiation under the integral gives $|P'_\tau(t)|\ge c_{\K}|t|^{-3}$ since all terms have the same sign. On either dyadic interval $U\le|t|\le2U$ the order-two bound is $O_L((U^3/N)^{1/2}U^{-1})$. Summing up to $U\le N^{1/3}$ and integrating the remaining amplitude absolutely gives $O_L(N^{-1/3})$. We may thus take $\eta=\min(1/J,1/3)$ since $N\ge m/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{slow}]
Use a pointwise slowly varying representative. The uniform convergence theorem and Potter bounds \cite[Theorems 1.2.1 and 1.5.6]{BGT} give uniform convergence on compact $t$-intervals inside $(0,\infty)$ and, for $0<\xi<1/2$ and sufficiently large $r,m$,
\[
 \max\{w(r)/w(m),w(m)/w(r)\}\le C_\xi\max\{(r/m)^\xi,(m/r)^\xi\}.
\]
In particular $w(m)$ and its reciprocal grow more slowly than any positive power, and the defining Laplace integrals converge.

\paragraph{Localization.}
Here $v$ denotes $v_{m+1}$ of Section~\ref{sec:errors}. Let $h$ denote $v$ or the trial function $g$ in \eqref{trial} with fixed $L$. In both cases $\|h\|_2=O_L(1)$ and $\int_0^T|h|^2\dd r\le C_L\sqrt{T/m}$ for $T\ge1$, by \eqref{local} applied to the last $L+1$ terms and the global bound for $T>m/2$. Fix $0<\delta<a/2$. Plancherel on $\re z=-\delta$ in \eqref{blaschke} gives $\int e^{2\delta r}|h|^2\dd r\le C_L D^m$ for some $D>1$. Indeed each $|B_y|$ is at most $1+2b/(a-\delta)$ on this line, and the integral of the squared first fraction is uniformly bounded. Thus for fixed sufficiently large $H$ the integral over $r>Hm$ remains exponentially small even with the factor $(r/m)^\xi$, by bounding $r^\xi e^{-\delta r}$ and taking $D e^{-\delta H}<1$.

For either $P(r)=w(r)$ or $P(r)=1/w(r+\kappa)$ with fixed $\kappa>0$, use Potter bounds for $P$ as well, since uniform convergence implies $w(r+\kappa)\sim w(r)$. For sufficiently large fixed $T$ and $0<\epsilon<1$, on $[T,\epsilon m]$ the integral of $(1+P(r)/P(m))|h|^2$ is $O_L(\epsilon^{1/2-\xi})$ by summing over intervals with successive upper endpoints $2^{-j}\epsilon m$. On $[\epsilon m,Hm]$ the ratio converges uniformly to one. On $[0,T]$ pair $P=w$ with $h=g$ and use Lemma~\ref{smooth} and local integrability, or pair $P=1/w(\cdot+\kappa)$ with $h=v$ and use local essential boundedness of $P$ and \eqref{local}. After division by $P(m)$ these contributions still vanish. Sending $m\to\infty$ and then $\epsilon\downarrow0$ proves
\[
 \int_0^\infty P(r)|h(r)|^2\dd r=P(m)(\|h\|_2^2+o(1))
\]
for these two pairings. By Lemma~\ref{global}, $\int |g|^2\dd\nu=O_{\K,L,\nu}(m^{-2\eta})=o(w(m))$. For the upper bound on $Q_m(w,\nu)/w(m)$ take $g$ and then $L\to\infty$. For the lower bound discard $[0,\kappa)$ and translate as in Section~\ref{sec:errors}, without truncation above. Cauchy--Schwarz in \eqref{variational} gives
\[
 Q_m(w,\nu)\ge Q_m(w)\ge e^{-2\kappa b}\left(\int_0^\infty |v(r)|^2/w(r+\kappa)\dd r\right)^{-1}.
\]
Let $\kappa\downarrow0$ after the large-$m$ limit. This proves $Q_m(w,\nu)\sim w(m)$ uniformly.

\paragraph{Moving normalization.}
Write $A=A_n(w,\nu)$, $C=\Cc$. The order argument of Section~\ref{sec:transfer} with $w(m)$ in place of $c$ and relative errors $o(1)$ yields $\aratio_{n,j}(A)/\aratio_{n,j}(C)\sim w(j)$ since $w(j-1)\sim w(j)$. For each target $k$ divide the second spectrum by $w(k)$ in Section~\ref{sec:reverse}. For every fixed offset $\ell$, $h_{k+\ell}/h_k\to1$ uniformly whenever defined. Here is a tail argument requiring only these local limits. Write $U_j=q_jR^j/(q_kR^k)$. For fixed $J$ the terms $U_{k\pm J}$, when present, are asymptotic to the corresponding normalized reference terms. By \eqref{right}--\eqref{left} both are at most $1/2$ for a sufficiently large fixed $J$ and large $k$. If fewer than $J$ indices are available on a side, it has no tail. Otherwise concavity of $\log U_j$ by Newton and $U_k=1$ give $\log U_{k\pm l}\le(l/J)\log U_{k\pm J}$, hence $U_{k\pm l}\le2^{-l/J}$ for $l\ge J$ on either available side. The uniform summable tails give \eqref{near} by truncation. The two circles now prove the result.
\end{proof}

\section{Grids reaching the origin}
\begin{theorem}[Central eigenvalues on real grids]\label{grid}
Assume the grid, free interval and weight hypotheses of \cite[Theorem 1.1]{Z20}, allowing $\ph(0)=0$, and let $w$ satisfy \eqref{W}, with $\nu$ as in Theorem~\ref{main}. In the notation of \cite{Z20} take $t_i=(i+1/2)/n$, $x_i=\ph(t_i)$, $w_i=\ph'(t_i)/n$ and $d_i=\chi(t_i)\sqrt{w_i}$. For fixed $0<q<1$ and $K_0<\infty$, uniformly for $|k-nq|\le K_0$,
\[
 \la_k(A_n(w,\nu))=c\la_k(\Cc)(1+o(1))
 =2\pi c\exp\left\{-nS_\ph((k-1/2)/n)+2\omega_q(\log\chi)\right\}(1+o(1)).
\]
In particular $\ph(t)=t$, $\chi=1$ gives $\Cc=H_{n,1}=[1/(i+j+1)]_{i,j=0}^{n-1}$ and the leading term $2\pi c\exp\{-nS_{\id}((k-1/2)/n)\}$.
\end{theorem}
\begin{proof}
For $\ph(0)>0$ combine Theorem~\ref{main} with \cite[Theorem 1.1]{Z20}. Suppose now $\ph(0)=0$. We first prove \eqref{edge} with uniform $o(1)$ error for $m\ge qn/2$ and $m<n$. Write $b=\ph(1)$. Among any such $m$ indices, at least $qn/8$ satisfy $x_i\ge a_*=\ph(q/4)>0$ for all large $n$, by counting the grid positions below $q/4$.

In \eqref{planch} take $\sigma=1$. The leading fraction is bounded by $2b/(1+t^2)$ even when the target approaches zero. Using only the factors with $y_j\ge a_*$ gives a product bound $\exp(-\eta n/(1+t^2))$ for some $\eta>0$. Thus on each fixed $[0,T]$ the squared mass is $O_T(n^{-1/2})$. The same holds after omitting any fixed number of preceding nodes. The bounded case and shifted lower bound of Section~\ref{sec:errors} follow unchanged.

For the upper bound put $L$ of the nodes above $a_*$ last among the preceding nodes. In \eqref{trial} the squared norm is at most $1+b/(a_*L)$. For large $|t|$ the cancellation estimate for $H_L$ is unchanged. For bounded $t$ we only need $|tH_L(\ii t)|\le2\sqrt{2b}$, which follows from $|t/(\ii t+y)|\le1$ for real $y>0$. Hence $\|g'\|_2$ is uniformly bounded for fixed $L$. The local mass bound just proved controls every term of \eqref{trial}, so Lemma~\ref{smooth}'s argument and the locally integrable upper bound apply. The same uniform bounds on $\|g\|_2,\|g^{\prime}\|_2$ for fixed $L$ give the finite-measure estimate at the end of Section~\ref{sec:errors}, with no change to the lower bound. This proves the asserted edge comparison. Applying \eqref{order} to this edge comparison as in Section~5.2 gives $\aratio_{n,k+j}(A)/\aratio_{n,k+j}(C)\to c$ for every fixed integer $j$, where $A=A_n(w,\nu)$ and $C=\Cc$.

The uniform reference gap of Section~\ref{sec:transfer} is unavailable here. First suppose $\log\chi$ is analytic near the free interval. By \cite[Sections 8 and 10.2]{Z20},
\[
 \log \aratio_{n,k+j}(C)=\log(2\pi)-n S_\ph((k+j-1/2)/n)
    +2\omega_q(\log\chi)+o(1),\qquad S_\ph'(q)>0.
\]
Subtract the case $j=0$ and use differentiability at $q$. For both matrices the ratio of the coefficient ratios at $k+j$ and $k$ tends to $\exp(-jS_\ph'(q))$. Proposition 9.1(ii) of \cite{Z20} applies to each since $k,n-k\to\infty$ and gives $\la_k/\aratio_{n,k}\to1$ for both. Their eigenvalue ratio tends to $c$.

For general admissible $\chi$, approximate $\log\chi$ within $\epsilon$ on a closed interior neighborhood of the free interval by a polynomial in $\ph(t)$, possible by strict monotonicity. Splice with the original logarithm by a smooth cutoff equal to one on a smaller neighborhood. This preserves the endpoint bounds. Undoing the modification changes each eigenvalue by factors between $e^{-2\epsilon}$ and $e^{2\epsilon}$ by the diagonal congruence argument of Section~\ref{sec:transfer}. Thus the limsup of the absolute logarithmic error in the eigenvalue ratio is at most $4\epsilon$. Let $\epsilon\downarrow0$ and use \cite[Theorem 1.1]{Z20} for the unmodified reference. The Hilbert instance uses \cite[Theorem 1.3]{Z20}. All limits hold along every sequence in the stated window.
\end{proof}

\section{A counterexample and numerical checks}
\subsection{A delay in the weight}
Fix $\delta>0$ and set $w(r)=\mathbf1_{[\delta,\infty)}(r)$. This weight has limit one but fails the lower-bound assumption in \eqref{W}. We have $F_w(s)=e^{-\delta s}/s$ and
\[
 \Ac=D_\delta C D_\delta^*,\qquad
 C=\Cc,\qquad D_\delta=\operatorname{diag}(e^{-\delta x_i}).
\]
As in the gap argument the eigenvalues equal those of $C^{1/2}(D_\delta^*D_\delta) C^{1/2}$. Since $e^{-2b\delta}\mathrm{Id}\le (D_\delta^*D_\delta)\le e^{-2a\delta}\mathrm{Id}$,
\[
 e^{-2b\delta}\le\frac{\la_k(\Ac)}{\la_k(C)}
 \le e^{-2a\delta}<1\qquad(1\le k\le n).
\]
Thus even the combination of $w(\infty)=1$ and $F_w(s)\sim 1/s$ as $s\downarrow0$ does not imply \eqref{goal}. This example does not assert necessity of every part of \eqref{W}.

\subsection{Clustered nodes and separated groups}
We use $d_i=10^{(-1)^i(i+1)}$ for $0\le i<n$ and two node lists in $[1,2]$,
\[
 x_i^{\rm cluster}=1+10^{-5}i/n,\qquad
 x_i^{\rm split}=1+i/(5n)+(4/5)\mathbf1_{\{2i\ge n\}} .
\]
At $n=32$ the ratio of the largest to the smallest $d_i$ is $10^{63}$. For the two weights
\[
 w_1(r)=1-e^{-r},\qquad w_2(r)=1+r^{-9/10}\quad(r>0),
\]
we evaluate the entries directly from $F_{w_1}(s)=1/(s(s+1))$ and $F_{w_2}(s)=1/s+\Gamma(1/10)s^{-1/10}$. The value of $w_2$ at zero is immaterial. The table reports $\la_k(A_n(w_j))/\la_k(A_n(1))$. Both limits are one.

\begin{center}
\begin{tabular}{lr@{\qquad}rr@{\qquad}rr}
\toprule
 & &\multicolumn{2}{c}{$w_1$}&\multicolumn{2}{c}{$w_2$}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
Nodes&$n$&$k=n/2$&$k=n$&$k=n/2$&$k=n$\\
\midrule
Cluster& 8&0.606713&0.703295&2.204451&1.701754\\
       &16&0.703297&0.778579&1.701748&1.443834\\
       &32&0.778580&0.836635&1.443831&1.292713\\
\addlinespace
Split  & 8&0.644650&0.559826&2.073589&2.195090\\
       &16&0.742168&0.662379&1.618589&1.744124\\
       &32&0.811622&0.746664&1.386517&1.484366\\
\bottomrule
\end{tabular}
\end{center}

In each column the distance from one decreases over the three sizes in each group. The theorem supplies no universal rate over weights. The script \texttt{anc/check23.py} uses Python and \texttt{mpmath} 1.3.0. It computes each symmetric spectrum at $14n+75$ and $14n+205$ decimal digits of working precision. The relative discrepancies between the two runs are below $10^{-15}$ for all 24 ratios. For the cluster at $n=32$ it also checks the extreme eigenvalues by matrix inversion. For any positive definite $H$,
\[
 \frac1{\tr(H^{-1})}\le\la_n(H)\le\frac1{\|H^{-1}\|_{\rm F}},
\]
by comparing the largest eigenvalue of $H^{-1}$ with its trace and Frobenius norm. For $H=A_{32}(1)$ the two bounds are approximately $1.06222596602643\cdot10^{-420}$ and $1.06222596602646\cdot10^{-420}$. The file \texttt{anc/check23.log} records the results. These are numerical consistency checks without interval certification.

\subsection{Oscillatory modes and the Hilbert grid}
For the complex test take $x_i=1+\ii(6i/(n-1)-3)$ and
$d_i=\ii^i 10^{((5i+2)\bmod 7)-3}$, where the index $i$ is an integer and $\ii=\sqrt{-1}$. We use $w_\pm(r)=1\pm e^{-r}$ and report the weighted to unweighted eigenvalue ratios. Of these two weights only $w_+$ satisfies Theorem~\ref{rate}. For a third test take
\[
 w_{\log}(r)=1+\int_0^r\frac{1-e^{-u}}{u}\dd u,\qquad
 F_{w_{\log}}(s)=\frac{1+\log(1+1/s)}s .
\]
Indeed the integrand equals $\int_0^1 e^{-tu}\dd t$, giving the formula by integration, with the principal logarithm. This weight is $\log r+O(1)$ at infinity. The final two columns divide the eigenvalue ratio by $w_{\log}(k)$ as in Theorem~\ref{slow}.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
&\multicolumn{2}{c}{$w_-$}&\multicolumn{2}{c}{$w_+$}&\multicolumn{2}{c}{$w_{\log}$}\\
$n$&$k=n/2$&$k=n$&$k=n/2$&$k=n$&$k=n/2$&$k=n$\\
\midrule
8&0.605405&0.703752&1.197891&1.119290&0.748704&0.714590\\
16&0.706881&0.793647&1.115975&1.066895&0.743930&0.789224\\
32&0.775384&0.842959&1.083220&1.050694&0.729361&0.804277\\
64&0.838694&0.883267&1.053912&1.037060&0.773918&0.820122\\
\bottomrule
\end{tabular}
\end{center}
The code evaluates $w_{\log}(k)=1+\gamma+\log k+\int_k^\infty e^{-u}\dd u/u$, with Euler's constant $\gamma$. The normalized logarithmic columns are still far from one at these sizes, and the logarithmic column for $k=n/2$ is nonmonotone. For the Hilbert case of Theorem~\ref{grid} with $w_-$ and $k=n/2$, the ratios at $n=12,24,48$ were $0.732016,0.797755,0.849302$. The script \texttt{anc/extra23.py} checks the complex rank-one identity at $s=1$ and repeats both tests at $3n+45$ and $3n+95$ decimal digits. The relative differences between runs are below $10^{-15}$, as checked when producing \texttt{anc/extra23.log}.

\paragraph{Atomic perturbation.}
For the oscillatory example take $w=1$ and $\nu=\delta_0+2\delta_1$. For $n=8,16,32,64$, the ratios at $k=n$ were $1.141937$, $1.064619$, $1.053359$ and $1.028129$. The script \texttt{anc/atoms23.py} compares the two rank-one updates with the transform $1/s+1+2e^{-s}$ and repeats the eigenvalue computation at the two precisions above.

\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used extensively in developing and checking the mathematical arguments, drafting the manuscript and preparing the numerical code.


\begin{thebibliography}{99}\small\raggedright\setlength{\itemsep}{3pt}
\bibitem{ASZ} A. C. Antoulas, D. C. Sorensen and Y. Zhou, On the decay rate of Hankel singular values and related issues, \emph{Systems Control Lett.} \textbf{46} (2002), 323--342.
\bibitem{BCW} E. L. Basor, Y. Chen and H. Widom, Determinants of Hankel matrices, \arx{math/0006070}.
\bibitem{BGT} N. H. Bingham, C. M. Goldie and J. L. Teugels, \emph{Regular Variation}, Cambridge University Press, 1987.
\bibitem{BT} B. Beckermann and A. Townsend, On the singular values of matrices with displacement structure, \arx{1609.09494}.
\bibitem{CEZ} S. Charpentier, N. Espoullier and R. Zarouf,
Generic divergence of Taylor coefficients under composition in
weighted Beurling--Sobolev spaces, \arx{2611.38611}.
\bibitem{BBL} J. Borcea, P. Br\"and\'en and T. M. Liggett, Negative dependence and the geometry of polynomials, \arx{0707.2340}.
\bibitem{BEZ} P. Borwein, T. Erd\'elyi and J. Zhang, M\"untz systems and M\"untz--Legendre polynomials, \emph{Trans. Amer. Math. Soc.} \textbf{342} (1994), 523--542.
\bibitem{BFZ} A. Borichev, K. Fouchet and R. Zarouf, On the Fourier coefficients of powers of a finite Blaschke product, \arx{2401.17520}.
\bibitem{Bo} A. B\"ottcher, Borodin--Okounkov and Szeg\H{o} for Toeplitz operators on model spaces, \arx{1307.0329}.
\bibitem{Ip} I. C. F. Ipsen, Relative perturbation results for matrix eigenvalues and singular values, \emph{Acta Numer.} \textbf{7} (1998), 151--201.
\bibitem{NS} A. I. Nazarov and I. A. Sheipak, Degenerate self-similar measures, spectral asymptotics and small deviations of Gaussian processes, \arx{1009.1252}.
\bibitem{PT} A. Pushnitski and S. Treil, The spectral map for weighted Cauchy matrices is an involution, \arx{2504.18707}.
\bibitem{St} \'U. F. Stef\'ansson, Asymptotic behavior of M\"untz orthogonal polynomials, \emph{Constr. Approx.} \textbf{32} (2010), 193--220.
\bibitem{Z20} S. Zhanakhmetov, The central eigenvalues of weighted Cauchy matrices with one free interval, \href{https://hexagonmath.org/2612.09815}{Hexagon 2612.09815} (2026).
\bibitem{Z21} S. Zhanakhmetov, Point counts and linear statistics for determinantal subsets of Cauchy matrices, \href{https://hexagonmath.org/2612.09856}{Hexagon 2612.09856} (2026).
\bibitem{Z22} S. Zhanakhmetov, Central eigenvalues of weighted Laplace kernels and a strong Szeg\H{o} formula, \href{https://hexagonmath.org/2612.09954}{Hexagon 2612.09954} (2026).
\end{thebibliography}
\end{document}